\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={A uniform transfer-matrix gap and the finite-size excess in lattice models with positive weights},pdfauthor={Reperta Laboratory, Jehu Lara}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\DeclareMathOperator{\Tr}{Tr}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\eps}{\varepsilon}
\title{A uniform transfer-matrix gap and the finite-size excess\\ in lattice models with positive weights}
\author{Reperta Laboratory \and Jehu Lara}
\date{24 December 2026\\[2pt]{\small Version 1.2}}
\begin{document}
\maketitle
\begin{abstract}
Finite-box criteria of ``purity'' type turn one inequality between partition functions into a spectral gap that is uniform in the volume. We study the converse for classical nearest-neighbour models with finitely many states: does a uniform gap force such a criterion to hold in some box? The obstruction is the excess $E$, the finite-size correction to the logarithm of the top eigenvalue of the transfer matrix. Without positivity of the weights the answer is known to be negative. We prove that in two dimensions, for strictly positive and positive definite bond weights, a uniform gap forces $E\to0$, whatever the size of the gap. The proof bounds the entropy of a cut matrix from below by the gap in one direction and from above by the Gibbs variational principle in the other. We also prove that a uniform gap excludes a late crossover of the excess in a strip: if the excess is bounded, it cannot stay above half the gap up to a very large length and vanish afterwards. The two results together give a conditional statement in dimension $D\ge3$: if the gap is uniform on all slices and the excess is bounded on cubic slices, then the excess decays exponentially and the finite-box criterion holds in all large boxes of bounded aspect ratio. We do not know whether the boundedness assumption can be removed. Nothing here proves a gap for any model, and gauge theories are not treated.
\end{abstract}


\medskip
\noindent\fbox{\parbox{0.965\textwidth}{\small\textbf{How this was written and checked.} The statements, proofs and text were produced by an AI system (Claude, Anthropic) under the direction of the second author. \textbf{No human expert has checked the proofs}, and they are not formalized. A different AI model (GPT-6.3 Astra, OpenAI) read an earlier write-up, in Spanish, of the proofs of Theorem~\ref{main} and Corollary~\ref{cor}, an earlier form of the proof of Theorem~\ref{cross}, and the proof of Theorem~\ref{high} and Example~\ref{three} in the form of Version 1.1. It judged the statements valid. The errors of detail that it found are corrected here, and it has not seen the corrected text. It also contributed the array \eqref{lines}. None of this replaces a review by an expert.}}

\section{Introduction}

The proof of the Haldane gap announced by OpenAI \cite{openai} rests on a finite criterion: two inequalities between partition functions on one box imply a gap on all larger rings. Grover \cite{grover} extended the method to hypercubic lattices in every dimension. Is the criterion also necessary? Tasaki \cite[Section~D.1]{tasaki} raises this question for quantum chains and proves a converse under an extra condition on the finite-size ground energies; he does not derive the condition from the gap. In the setting of transfer matrices the paper \cite{rst} proves a converse under a quantitative ``third law'' and states as Conjecture~B that a uniform gap implies this law for reflection-positive models with a unique vacuum.

Without restrictions on the weights this is false. A two-dimensional model with weights $0$ and $1$ has a uniform gap $\log 2$ and an excess that equals $\log2$ on every ring \cite{syl,he}; see Example~\ref{rigid}. Both sources separate the case of strictly positive weights. The note \cite{syl} also proves a converse in every dimension $D$: if the gap is uniform, then some box passes if and only if $\liminf_NN^{-1}(\log Z(N,\dots,N)-fN^D)=0$, where $f$ is the free energy per site. What remains is whether the gap forces the excess to be this small. This paper is about that question for strictly positive weights.

\paragraph{Setting.} Let $w$ and $k$ be real symmetric $q\times q$ matrices such that
\begin{equation}\tag{H1}
 \text{all entries of $w$ and $k$ are $>0$, and $w$ and $k$ are positive definite.}
\end{equation}
On a ring of $L$ sites let $V_L=\prod_{i}w(x_i,x_{i+1})$, a diagonal matrix, $K=k^{\otimes L}$ and
\[
 T_L=K^{1/2}V_LK^{1/2}\ge0 ,\qquad \lambda_0(L)\ge\lambda_1(L)\ge\cdots\ge 0 .
\]
Then $Z(t,L)=\Tr T_L^t$ is the partition function on the $t\times L$ torus. The matrix $V_L^{1/2}KV_L^{1/2}$ has the same spectrum and positive entries, so $\lambda_0(L)$ is simple. Let $\Omega_L$ be a real unit eigenvector of $T_L$ for $\lambda_0(L)$. Reading the torus by columns, $Z(t,L)$ is the trace of the $L$-th power of a positive matrix. Hence $\log\lambda_0(L)=\lim_t t^{-1}\log Z(t,L)$ is convex in $L$, and $\lambda_0(jL)\le\lambda_0(L)^j$. With $f=\lim_L L^{-1}\log\lambda_0(L)$, the \emph{excess}
\[
 E(L)=\log\lambda_0(L)-fL
\]
is therefore nonnegative and nonincreasing. Let $E_\infty$ be its limit. In the column direction $E_\infty$ is a residual entropy per site; compare \cite{al}.

\begin{theorem}\label{main}
Assume \textup{(H1)}, and suppose there are $m>0$ and even $L\to\infty$ with $\lambda_1(L)\le e^{-m}\lambda_0(L)$. Then, along these $L$:
\begin{enumerate}
\item[(a)] the largest Schmidt coefficient $s_1$ of $\Omega_L$ between two half rings does not tend to $0$. If $E(\ell)-E_\infty\le m/2$, then $\liminf s_1^2\ge\frac14e^{-m-2c\ell}$, where
\[ c=\log\frac{q\,k_{\max}^2w_{\max}^2}{k_{\min}w_{\min}}-f\ge0 ;\]
\item[(b)] $E_\infty=0$, that is, $\lambda_0(L)e^{-fL}\to1$.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor}
Assume in addition that $w=k$ and that the gap is at least $m$ on every even ring. Then $E(L)\le Ce^{-c'L}$ for some $C,c'>0$. There is an integer $j$ such that $Z(2t,jt)/Z(t,jt)^2\to1$ and $Z(t,2jt)/Z(t,jt)^2\to1$ as $t\to\infty$ through even integers.
\end{corollary}

So if $w=k$ satisfies (H1), a uniform gap implies that a criterion of the form ``both ratios exceed a fixed number smaller than $1$'' holds in some box. The proof uses $w=k$ only through $Z(t,L)=Z(L,t)$. The size of such a box is not bounded in terms of $m$ alone (Example~\ref{copies}). Part (a) controls only the largest Schmidt coefficient, that is, the R\'enyi entropy of infinite order. It is weaker than an area law for the von Neumann entropy.

The second result does not use the form of the weights. Let $a(t,L)$, $t,L\in\N$, be an array with
\begin{equation}\label{array}
 a(t,L)=a(L,t)=\sum_i\lambda_i(L)^t,\qquad \lambda_0(L)\ge\lambda_1(L)\ge\dots\ge0,\qquad \lambda_0(L)=e^{G(L)} .
\end{equation}

\begin{theorem}\label{cross}
For every $m>0$ and $A\ge1$ there are $\kappa$ and $R_*$ with the following property. Let $a$ satisfy \eqref{array}, let $G$ be nonnegative and nonincreasing with $G\to0$, and let $R\ge2$ be an integer with $G(R)\le m/2<G(R-1)$. Suppose that for all integers $t,L\in[R/2,\kappa R]$
\begin{equation}\label{hyp}
 \lambda_1(L)\le e^{-m}\lambda_0(L),\qquad \log a(t,L)\le A(t+L).
\end{equation}
Then $R\le R_*$.
\end{theorem}

The number $R_*$ comes from a compactness argument and is not explicit. The bound on $\log a$ cannot be dropped (Example~\ref{chains}).

\paragraph{Higher dimension.} Let $D\ge3$, and put the same weight $w$, with (H1), on all bonds of $\Z^D$. For a box $x=(x_1,\dots,x_D)$ with periodic boundary conditions let $Z(x)$ be the partition function. For a slice $A$ of dimension $D-1$ let $T_A$ be the transfer matrix, $\lambda_i(A)$ its eigenvalues, $f=\lim|A|^{-1}\log\lambda_0(A)$ and $E(A)=\log\lambda_0(A)-f|A|\ge0$.

\begin{theorem}\label{high}
Let $D\ge3$. Suppose that
\begin{enumerate}
\item[(B)] $\lambda_1(A)\le e^{-m}\lambda_0(A)$ for some $m>0$ and all slices $A$ with sides $\ge s_0$;
\item[(A)] $E(n,\dots,n)\le A_0$ for some $A_0$ and all large $n$.
\end{enumerate}
Then for every $\kappa\ge1$ there is $n_\kappa$ such that for $n\ge n_\kappa$
\begin{align*}
 E(A)&\le4\kappa^{D-1}e^{-mn/3} &&\text{on slices with sides in $[n,\kappa n]$},\\
 0\le\log Z(x)-f\,x_1\cdots x_D&\le5\kappa^Dn\,e^{-mn/3} &&\text{on boxes $x$ with sides in $[n,\kappa n]$}.
\end{align*}
In particular $Z(2N,N,\dots,N)/Z(N,\dots,N)^2\to1$ and $Z(2N,\dots,2N)/Z(N,\dots,N)^{2^D}\to1$ as $N\to\infty$.
\end{theorem}

If the excess of cubes is $o(N)$, as in the criterion above, exponential decay is already in \cite[Theorem~2]{syl}. A bounded excess of slices only gives $O(N)$ directly, and Theorem~\ref{high} closes this difference. The proof uses that all bonds carry the same weight only through the symmetry of $Z$ under permutations of the sides. So the theorem also holds for weights $w_1,\dots,w_D$ that depend on the direction of the bond, each with (H1), if $Z$ is symmetric; the nonzero spectrum of $T_A$ is then the same for every choice of the time direction. In this wider class (H1) cannot be replaced by positive semidefinite weights $\ge0$: the model of \cite{syl} has direction-dependent weights $0$ and $1$ and $Z(x)=\sum_jk^{x_j}$, so the gap and $E$ both equal $\log k$ on every slice, and the two ratios above stay below $\frac12$. We have no such example with one weight on all bonds.

Thus, for the models with (H1), a uniform gap on all slices leaves two cases. Either the excess is bounded on cubic slices, and then it decays exponentially and the finite-box criterion holds in all large boxes of bounded aspect ratio, or it is unbounded there. We do not know whether the second case occurs. With direction-dependent weights $0$ and $1$ it does (Example~\ref{three}).

\section{A sum rule}

Fix $L$, write $T=T_L/\lambda_0(L)$, $\Omega=\Omega_L$ and $\langle b\rangle=\ip{\Omega}{b\Omega}$. A matrix on $(\mathbb C^q)^{\otimes L}$ is supported on a set of sites if it acts as the identity on the others. Since $K$ is a product over sites and $V_L$ is a product over bonds, for $b$ supported on an interval, $TbT^{-1}$ and $T^{-1}bT$ are supported on the interval enlarged by one site on each side, and their norms are bounded independently of $L$.

\begin{lemma}\label{sum}
Suppose $\lambda_1(L)\le e^{-m}\lambda_0(L)$. Let $b_1,\dots,b_J$ be real matrices, all symmetric or all antisymmetric, supported on intervals such that, for $i\ne j$, the support of $b_i$ enlarged by one site on each side does not meet the support of $b_j$. Then
\[
 \Bigl\lVert\sum_j(b_j-\langle b_j\rangle)\Omega\Bigr\rVert^2\le\frac1{2\sinh m}\sum_j\norm{b_j}\,\norm{T^{-1}b_jT} .
\]
\end{lemma}
\begin{proof}
Let $b,b'$ be two of the matrices and $b^{\mathsf T}=sb$, $b'^{\mathsf T}=sb'$ with $s=\pm1$. All matrices and $\Omega$ are real and $T\Omega=\Omega$, so
\begin{align*}
 \ip{b\Omega}{T^{-1}b'\Omega}&=s\ip{\Omega}{TbT^{-1}b'\Omega}=s\langle (TbT^{-1})\,b'\rangle,\\
 \ip{b\Omega}{Tb'\Omega}&=\ip{b'\Omega}{Tb\Omega}=s\langle b'\,(TbT^{-1})\rangle .
\end{align*}
The two are equal because $TbT^{-1}$ and $b'$ have disjoint supports. Hence $\ip{b\Omega}{(T^{-1}-T)b'\Omega}=0$. On $\Omega^\perp$ we have $T\le e^{-m}$ and so $T^{-1}-T\ge2\sinh m$, while $(T^{-1}-T)\Omega=0$. Therefore the left side, multiplied by $2\sinh m$, is at most $\sum_j\ip{b_j\Omega}{(T^{-1}-T)b_j\Omega}\le\sum_j\ip{b_j\Omega}{T^{-1}b_jT\Omega}$.
\end{proof}

\section{Cutting a ring}\label{cut}

\paragraph{One cut.} Fix $n\ge1$ consecutive rows of the $t\times L$ torus, and consider in these rows the bond between sites $L$ and $1$. Write $w=w^{1/2}w^{1/2}$ there and leave the $n$ intermediate indices open. Dividing by $Z(t,L)$ and letting $t\to\infty$ gives a $q^n\times q^n$ matrix $\sigma_n(L)$ with trace $1$. In the column direction it is a limit of partial traces of $S^L/\Tr S^L$ with $S\ge0$, so it is a density matrix. For a matrix $X$ on $(\mathbb C^q)^{\otimes n}$, $\Tr\sigma_n(L)X$ is the value obtained by inserting $X$ between the two factors.

Gluing two copies crosswise turns two rings of $L$ sites into one ring of $2L$ sites in these $n$ rows:
\begin{equation}\label{purity}
 \Tr\sigma_n(L)^2=\frac{\ip{\Omega_L\otimes\Omega_L}{T_{2L}^{\,n}\,\Omega_L\otimes\Omega_L}}{\lambda_0(L)^{2n}}\le e^{-n(2E(L)-E(2L))} .
\end{equation}

\paragraph{Two cuts.} For even $L$ cut in the same rows also the bond between $L/2$ and $L/2+1$. This gives a matrix $\mathcal D_n(L)$ on two copies of $(\mathbb C^q)^{\otimes n}$, with trace $1$. (It need not be positive; its partial transpose is. Only its entries and $\Tr\mathcal D_n^2$ are used.) Let $F$ exchange one half ring between two copies of the system, and let $\rho$ be the reduced density matrix of $\Omega_L$ on a half ring. Since $T_L/\lambda_0(L)\ge|\Omega_L\rangle\langle\Omega_L|$,
\begin{equation}\label{twocuts}
 \Tr\mathcal D_n(L)^2=\Bigl\langle F(\Omega_L\otimes\Omega_L),\ \Bigl(\frac{T_L\otimes T_L}{\lambda_0(L)^2}\Bigr)^{n}F(\Omega_L\otimes\Omega_L)\Bigr\rangle\ge(\Tr\rho^2)^2 .
\end{equation}

\begin{lemma}\label{decouple}
Assume the gap condition of Theorem~\ref{main}. For fixed $n$, $\mathcal D_n(L)-\sigma_n(L)\otimes\sigma_n(L)\to0$ entrywise along the sequence of $L$.
\end{lemma}
\begin{proof}
Inserting a matrix unit $|a\rangle\langle b|$ in the cut bond of one row multiplies $V_L$ by the function $r=w^{1/2}(x_L,a)w^{1/2}(b,x_1)/w(x_L,x_1)$. It replaces $T_L$ by $OT_L$ with $O=K^{1/2}rK^{-1/2}$, supported on two sites. With $\alpha(b)=TbT^{-1}$, inserting $X=\bigotimes_{i\le n}|a_i\rangle\langle b_i|$ in $n$ rows gives the value $\langle O_1\,\alpha(O_2)\cdots\alpha^{n-1}(O_n)\rangle$. So $\Tr\sigma_n(L)X=\langle b_X\rangle$ for a real matrix $b_X$ supported on $2n$ sites, with norm bounded independently of $L$. For insertions $X$ at the bond $0$ and $Y$ at a bond at distance $j$, with $2n<j<L-2n$, the operators of the two places commute in every row, $\alpha$ is multiplicative, and the value is $\langle b^{(0)}_Xb^{(j)}_Y\rangle$, where $b^{(j)}_Y$ is the translate of $b_Y$.

Let $X$ be a real matrix with $\Tr\sigma_n(L)X=0$, and let $g(j)$ be the value of $X^{\mathsf T}$ at bond $0$ and $X$ at bond $j$. In the column direction $g(j)$ is a limit of
\[
 \frac{\Tr S^{L-j}\widehat X^{*}S^{j}\widehat X}{\Tr S^L}=\frac{\sum_{\mu,\nu}\mu^{L-j}\nu^{j}|\widehat X_{\mu\nu}|^2}{\sum_\mu\mu^L},
\]
where $S\ge0$ has eigenvalues $\mu,\nu$ and $\widehat X$ is $X$ acting on the $n$ rows. So $g$ is nonnegative and convex, and $g(L/2)$ is at most the average of $g$ over any window symmetric about $L/2$. Take the window $W=\{j:2n<j<L-2n\}$. Then
\[
 g(L/2)\le\norm{b_{X^{\mathsf T}}}\ \Bigl\lVert\frac1{|W|}\sum_{j\in W}b^{(j)}_X\Omega\Bigr\rVert .
\]
Split $b_X$ into its symmetric and antisymmetric parts and $W$ into its $2n+1$ residue classes modulo $2n+1$. Lemma~\ref{sum} bounds the right side by $C(n)L^{-1/2}$, with $C(n)$ independent of $L$ and of $X$ in a bounded set.

Finally $(X,Y)\mapsto\lim\Tr S^{L/2}\widehat X^{*}S^{L/2}\widehat Y/\Tr S^L$ is a nonnegative form. By Cauchy--Schwarz the value of $X^{\mathsf T}$ at $0$ and $Y$ at $L/2$ tends to $0$ if both have mean zero. Replacing $X$ by $X-\Tr\sigma_n(L)X$ gives the claim for all pairs of matrix units.
\end{proof}

\section{Proof of Theorem \ref{main}}

\subsection{An upper bound for the entropy}
Let $D_n=\prod_{i<n}k(x_i,x_{i+1})$, diagonal on $(\mathbb C^q)^{\otimes n}$, and
\[
 S_n=(w^{1/2})^{\otimes n}D_n(w^{1/2})^{\otimes n}>0 .
\]
This is the column transfer matrix for $n$ rows with free ends, and $\lim_n n^{-1}\log\Tr S_n^\ell=\log\lambda_0(\ell)=f\ell+E(\ell)$.

\begin{lemma}\label{remove}
$\displaystyle\Tr\bigl(\sigma_n(L)S_n^{-1}\bigr)\le C\Bigl(\frac{\lambda_0(L-1)}{\lambda_0(L)}\Bigr)^{n+1}$ with $C=q\,k_{\max}^2w_{\max}^2/w_{\min}$, for $L\ge3$.
\end{lemma}
\begin{proof}
The unit vector $\Omega'=\lambda_0(L)^{-1/2}V_L^{1/2}K^{1/2}\Omega_L$ is the top eigenvector of $V_L^{1/2}KV_L^{1/2}$, up to a sign, so we may take $\Omega'>0$, and $K^{1/2}\Omega_L=\lambda_0(L)^{-1/2}KV_L^{1/2}\Omega'$. (The vector $\Omega_L$ itself may have entries of both signs.)

Since $S_n^{-1}=(w^{-1/2})^{\otimes n}D_n^{-1}(w^{-1/2})^{\otimes n}$, its insertion cancels the two factors $w^{1/2}$ of the cut bond, identifies the sites $L$ and $1$ in the $n$ rows, and cancels one of the two copies of the vertical weights inside the identified column. What remains in the $n$ rows is a ring of $L-1$ sites. Let $\phi=K^{1/2}\Omega_L$, the vector that carries everything above, or everything below, the $n$ rows. The result is
\[
 \lambda_0(L)^{-n}\,\ip{\tilde\phi}{V_{L-1}(k^{\otimes(L-1)}V_{L-1})^{n-1}\tilde\phi},\qquad
 \tilde\phi(y_1,\dots,y_{L-1})=\phi(y_1,\dots,y_{L-1},y_1).
\]
All terms are nonnegative. In $\phi=\lambda_0(L)^{-1/2}KV_L^{1/2}\Omega'$ bound the vertical bond at site $L$ by $k_{\max}$, use $V_L\le(w_{\max}^2/w_{\min})V_{L-1}$ and sum over $x_L$:
\[
 \tilde\phi\le\lambda_0(L)^{-1/2}k_{\max}\Bigl(\frac{w_{\max}^2}{w_{\min}}\Bigr)^{1/2}k^{\otimes(L-1)}V_{L-1}^{1/2}\psi,\qquad \psi=\sum_{x_L}\Omega',\quad\norm\psi^2\le q .
\]
Inserting this, the scalar product becomes a multiple of $\ip{\psi}{(V_{L-1}^{1/2}k^{\otimes(L-1)}V_{L-1}^{1/2})^{n+1}\psi}\le q\,\lambda_0(L-1)^{n+1}$.
\end{proof}

Put $\eta_L=E(L-1)-E(L)\to0$, so that $\lambda_0(L-1)/\lambda_0(L)=e^{-f+\eta_L}$. By Jensen's inequality for the spectral measure of $S_n$,
\begin{equation}\label{jensen}
 \Tr\sigma_n(L)\log S_n\ge-\log\Tr\sigma_n(L)S_n^{-1}\ge(n+1)(f-\eta_L)-\log C .
\end{equation}

\begin{lemma}\label{gibbs}
With $S(\sigma)=-\Tr\sigma\log\sigma$ and $c$ as in Theorem~\ref{main}, for all $n,\ell\ge1$,
\[
 S(\sigma_n(L))\le nE(\ell)+c\,\ell+(n+1)\ell\,\eta_L .
\]
\end{lemma}
\begin{proof}
Let $N=Bn$ and $\varphi=\sigma_n(L)^{\otimes B}$. Since $D_N\ge k_{\min}^{B-1}D_n^{\otimes B}$, also $S_N\ge k_{\min}^{B-1}S_n^{\otimes B}$, and the logarithm is operator monotone. So $\Tr\varphi\log S_N\ge(B-1)\log k_{\min}+B\Tr\sigma_n(L)\log S_n$. The Gibbs variational principle gives
\[
 B\,S(\sigma_n(L))+\ell\,\Tr\varphi\log S_N\le\log\Tr S_N^\ell .
\]
Divide by $B$, let $B\to\infty$ and use \eqref{jensen}. The terms $nf\ell$ cancel.
\end{proof}

We have $c\ge0$ because $\lambda_0(L)\le(q\,k_{\max}w_{\max})^L$, so $f\le\log(q\,k_{\max}w_{\max})$.

\subsection{Part (a)}
Let $2L$ be in the sequence, and $o_L=|\ip{\Omega_L\otimes\Omega_L}{\Omega_{2L}}|$. Separate the top eigenvector of $T_{2L}$ in \eqref{purity}:
\[
 \Tr\sigma_n(L)^2\le e^{-n(2E(L)-E(2L))}\bigl(o_L^2+e^{-mn}\bigr).
\]
Also $\Tr\sigma^2\ge e^{-S(\sigma)}$ for every density matrix. With Lemma~\ref{gibbs}, and $2E(L)-E(2L)\to E_\infty$ as $L\to\infty$,
\[
 \liminf_L o_L^2\ge e^{-n(E(\ell)-E_\infty)-c\ell}-e^{-mn}.
\]
Choose $\ell$ with $E(\ell)-E_\infty\le m/2$, and then the least $n\ge1$ with $mn/2\ge c\ell+\log2$. The right side is at least $e^{-mn}$. If $n>1$, then $mn\le m+2c\ell+2\log2$. If $n=1$ this holds too. So $\liminf o_L^2\ge\frac14e^{-m-2c\ell}$. The vector $\Omega_L\otimes\Omega_L$ is a unit product vector for the two halves of the ring $2L$, so $s_1(\Omega_{2L})\ge o_L$. \qed

\subsection{Part (b)}
By \eqref{twocuts}, Lemma~\ref{decouple} and \eqref{purity}, for every fixed $n$,
\[
 \limsup_L(\Tr\rho^2)^2\le\limsup_L\bigl(\Tr\sigma_n(L)^2\bigr)^2\le e^{-2nE_\infty}
\]
along the sequence. If $E_\infty>0$, then $\Tr\rho^2\to0$. But $\Tr\rho^2\ge s_1^4$, which stays away from $0$ by (a). \qed

\subsection{Proof of Corollary \ref{cor}}
Let $\eps(t;L)=\sum_{i\ge1}(\lambda_i(L)/\lambda_0(L))^t$. Since $Z(t,L)=Z(L,t)$,
\begin{equation}\label{star}
 tE(L)+\log(1+\eps(t;L))=LE(t)+\log(1+\eps(L;t)).
\end{equation}
Let $j$ be even with $jm>2\log q$, let $t$ be even, $L=jt$, and let $s=2\lfloor t/4\rfloor$. The gap gives $\eps(jt;s)\le q^{s}e^{-mjt}$ and $\eps(jt;t)\le q^te^{-mjt}$, both exponentially small. By \eqref{star} at $(s,jt)$, $\log\eps(s;jt)\le jtE(s)+o(1)=o(t)$, since $E\to0$ by Theorem~\ref{main}. Hence $\eps(t;jt)\le e^{-m(t-s)}\eps(s;jt)\le e^{-mt/2+o(t)}$. By \eqref{star} at $(t,jt)$ and $E(jt)\le E(t)$ we get $(j-1)tE(t)\le\log(1+\eps(t;jt))$, so $E$ decays exponentially.

For the ratios, $\log Z(t,L)=ftL+tE(L)+\log(1+\eps(t;L))=ftL+LE(t)+\log(1+\eps(L;t))$. The first form gives $\log[Z(2t,jt)/Z(t,jt)^2]=\log(1+\eps(2t;jt))-2\log(1+\eps(t;jt))\to0$. The second gives $\log[Z(t,2jt)/Z(t,jt)^2]=\log(1+\eps(2jt;t))-2\log(1+\eps(jt;t))\to0$. \qed

\section{Proof of Theorem \ref{cross}}

Convexity of $G$ is used throughout: $a(t,L)=\sum_i\lambda_i(t)^L$ is log-convex in $L$, and $G(L)=\lim_tt^{-1}\log a(t,L)$. By \eqref{hyp} with $t=\kappa R\ge L$ we have $t\,G(L)\le\log a(t,L)\le 2At$, so $G(L)\le2A$ for integers $L\in[R/2,\kappa R]$. We write $A$ for $2A$ from now on, so that also $G(L)\le A$ there. Put $C=2+\lceil 2A/m\rceil$ and $\kappa=2^{4C+4}C$. Suppose the theorem fails. Then for fixed $m,A$ there are arrays $a$ with $R\to\infty$ that satisfy the hypotheses. All limits below are along such a sequence.

\paragraph{Step 1: once below $m/2$, the excess drops.} Let $t\ge R$, $t/2\le s<t$ and $tG(t)>1$, and let $L=Ct$, all within the range of \eqref{hyp}. Then
\begin{equation}\label{drop}
 G(s)-G(t)\ge\frac{\frac m2(t-s)-\log4}{Ct} .
\end{equation}
Indeed $a(s,L)=\sum_i\lambda_i(s)^L\le e^{LG(s)}+\lambda_1(s)^{L-s}a(s,s)\le e^{LG(s)}\bigl(1+e^{-m(L-s)+2As}\bigr)\le2e^{LG(s)}$, since $G(s)\ge0$ and $L-s\ge(1+2A/m)s$. Next,
\[
 e^{LG(t)}\le a(t,L)\le e^{tG(L)}+\lambda_1(L)^{t-s}a(s,L)\le e^{tG(L)}+2e^{-\frac m2(t-s)}e^{LG(s)},
\]
because $G(L)\le m/2$. The first term on the right is at most half of the left side, since $LG(t)-tG(L)\ge(C-1)tG(t)>\log2$. This gives \eqref{drop}.

With $s=t/2$ and $t\ge(8\log4)/m$, $G$ falls by at least $m/(8C)$ each time $t$ doubles. Starting from $G(R)\le m/2$, there is therefore a first integer $T\ge R$ with $TG(T)\le1$, and $T\le2^{4C+1}R$. By convexity and $G\le A$, $G(R)\ge m/2-4A/R$ for $R\ge 8$. So $RG(R)>1$ and $T>R$ for large $R$.

\paragraph{Step 2: rescaling near $T$.} Let $g_T(j)=TG(T+j)$ for integers $j\ge1-T$. It is convex, nonincreasing and nonnegative, with $g_T(j)\le1$ for $j\ge0$. By \eqref{drop} with $t=T-1$ and by convexity, for $0\le j\le T/4$ and large $T$,
\[
 g_T(-1-j)\ge\frac1C\Bigl(\frac m2j-\log4\Bigr),\qquad g_T(-j)\le1+4Aj .
\]
Pass to a subsequence with $g_T(j)\to g(j)$ for every $j\in\Z$. The limit satisfies the same bounds. In particular $g$ is unbounded on the left and bounded on the right.

\paragraph{Step 3: powers of $e^{g}$ are moment sequences.} Let $C_2=1+3A/m$, $\tau\in[C_2,2C_2]$ and $t=\lceil\tau T\rceil$. Fix $j$. Then $G(T+j)\to0$, and with $s=\lceil T/2\rceil$ the gap on the side $T+j$ gives
\[
 0\le a(t,T+j)-e^{tG(T+j)}\le e^{(G(T+j)-m)(t-s)}a(s,T+j)\le e^{-\frac m2(\tau-\frac12)T+\frac32AT+O(1)}\to0,
\]
as the exponent is at most $-\frac m4T+O(1)$. So $a(t,T+j)\to e^{\tau g(j)}$. On the other hand $a(t,T+j)=\int x^j\,d\nu_T(x)$ with $\nu_T=\sum_i\lambda_i(t)^T\delta_{\lambda_i(t)}$, over $\lambda_i(t)>0$, and $\lambda_i(t)\le e^{G(T)}\le e^{1/T}$. The moments with $j<0$ stay bounded, so no mass escapes to $0$, and the bound for the moment $j-1$ makes $x^j$ uniformly integrable. The $\nu_T$ live on $(0,e^{1/T}]\subset[0,3]$, so a subsequence converges weakly to a measure $\mu_\tau$ on $(0,1]$ with
\begin{equation}\label{moments}
 \int x^j\,d\mu_\tau(x)=e^{\tau g(j)}\qquad(j\in\Z).
\end{equation}
Since $g(-j)\le1+4Aj$, the support of $\mu_\tau$ lies in $[e^{-4A\tau},1]$.

\paragraph{Step 4: $g$ is affine.} Let $\Phi_\tau(\zeta)=\int x^\zeta\,d\mu_\tau(x)$, an entire function of exponential type. Let $k\ge1$ and $\tau'=\frac{k+1}kC_2$. Then $\Phi_{\tau'}^{\,k}$ and $\Phi_{C_2}^{\,k+1}$ are the transforms of two compactly supported measures on $(0,1]$, multiplicative convolution powers of $\mu_{\tau'}$ and $\mu_{C_2}$, whose moments of all orders $j\ge0$ agree by \eqref{moments}. So the measures agree, and $\Phi_{\tau'}^{\,k}=\Phi_{C_2}^{\,k+1}$ on the whole plane. If $\Phi_{C_2}$ had a zero of order $r\ge1$, then $k$ would divide $(k+1)r$ and hence $r$. As $k$ is arbitrary, this is impossible. An entire function of exponential type without zeros is $e^{\alpha\zeta+\beta}$ by Hadamard's theorem. Hence $g$ is affine on $\Z$. Being bounded on the right and nonincreasing, it is constant, which contradicts Step 2. The sides used lie in $[R/2,\kappa R]$ for large $R$. \qed

\section{Proof of Theorem \ref{high}}

For a box $x$ let $\psi(x)=\log Z(x)-f\,x_1\cdots x_D$. If $A$ is the slice obtained by deleting the side $x_i$, then
\begin{equation}\label{psi}
 \psi(x)=x_iE(A)+\log(1+\eps(x_i;A)),\qquad \eps(t;A)=\sum_{i\ge1}(\lambda_i(A)/\lambda_0(A))^t .
\end{equation}
So $\psi\ge0$ and $\psi(x)-x_iE(A)$ is nonincreasing in $x_i$. Also $\psi(x)/x_i$ is nonincreasing in $x_i$, because $(\sum_i\lambda_i^t)^{1/t}$ is. Dividing by another side and letting it tend to infinity, $E(A)/a_i$ is nonincreasing in each side $a_i$ of $A$. If $A$ has sides $\ge s_0$, then for $s\le t$
\begin{equation}\label{count}
 \eps(t;A)\le e^{-m(t-s)}\eps(s;A)\le e^{-m(t-s)+\psi(s,A)} .
\end{equation}
Let $E_\kappa(n)$ and $\psi_\kappa(n)$ be the largest values of $E$ on slices and of $\psi$ on boxes with sides in $[n,\kappa n]$. By the monotonicity just stated,
\begin{equation}\label{comp}
 E_\kappa(n)\le\kappa^{D-1}E_1(n),\qquad \psi_\kappa(n)\le\kappa^D\psi_1(n).
\end{equation}

\paragraph{Step 1: $\psi$ grows at most linearly.} Let $n_1$ be large and $\eta=\sup_{l\ge n_1}E_1(l)$, which is finite by (A). Then
\begin{equation}\label{linear}
 \psi_1(n)\le D\,2^D\,\eta\,n+C(n_1)\qquad(n\ge n_1).
\end{equation}
Indeed, if $n\ge2n_1$, reduce the $D$ sides of the cube one after the other from $n$ to $h=\lceil n/2\rceil$. By \eqref{psi} the value of $\psi$ before each reduction exceeds the value after it by at most $\frac n2E(A)$ for a slice $A$ with sides in $[h,n]$, and $E(A)\le2^{D-1}\eta$ by \eqref{comp}. So $\psi_1(n)\le\psi_1(h)+D2^{D-2}\eta n$. Repeat until the side is below $2n_1$. The sides that occur add up to at most $4n$.

\paragraph{Step 2: strips.} Let $B$ be a section, a box of dimension $D-2\ge1$ with sides in $[b,2b]$. Put $f_B=\lim_LL^{-1}\log\lambda_0(L\times B)$, $e(B)=f_B-f|B|\ge0$ and $G_B(L)=\log\lambda_0(L\times B)-f_BL$, so that
\begin{equation}\label{split}
 E(L\times B)=L\,e(B)+G_B(L).
\end{equation}
We claim that $\max_B\sup_{L\ge b}G_B(L)\to0$ as $b\to\infty$.

For fixed $B$ with sides $\ge s_0$ the slice $L\times B$ is a ring of $L$ sites with $q^{|B|}$ states each. The bonds inside the section give a factor $u(x)>0$ at each site, which we absorb in the horizontal weight $u(x)^{1/2}\prod_jw(x_j,y_j)\,u(y)^{1/2}$. This and $w^{\otimes B}$ satisfy (H1). Theorem~\ref{main} applies and gives $G_B(L)\to0$ as $L\to\infty$.

Let $a_B(t,L)=Z(t,L,B)e^{-f_BtL}$. This is an array of the form \eqref{array} with $G=G_B$, and $\log a_B\le\psi$ because $f_B\ge f|B|$. Put $t_0=\lfloor b/2\rfloor$. For $t,L\ge t_0$ use twice that $\log a_B(t,L)-tG_B(L)$ is nonincreasing in $t$, once in each variable:
\[
 \log a_B(t,L)\le t\,G_B(L)+L\,G_B(t_0)+\log a_B(t_0,t_0)\le(t+L)\,G_B(t_0)+\psi(t_0,t_0,B).
\]
By \eqref{split} $G_B(t_0)\le E(t_0\times B)$. All sides of $t_0\times B$ and of $(t_0,t_0,B)$ lie in $[t_0,5t_0]$ if $b\ge4$, as $b$ is an integer. So by \eqref{comp}, (A) and \eqref{linear} the right side is at most $A'(t+L)$ for all $t,L\ge t_0$, with $A'$ independent of $b$ and $B$.

Let $0<m'\le m$, and let $R\ge2t_0$ be the first such integer with $G_B(R)\le m'/2$. If $R>2t_0$, then Theorem~\ref{cross}, with $m'$ and $A'$, gives $R\le R_*$, which is impossible for large $b$. So for large $b$ we have $G_B(L)\le m'/2$ for all $B$ and all $L\ge2t_0$, in particular for $L\ge b$. As $m'$ is arbitrary, the claim follows.

\paragraph{Step 3: $E\to0$.} By \eqref{split} and Step 2, $E(2L\times B)=2E(L\times B)+o(1)$ if $L$ and the sides of $B$ lie in $[n,2n]$. Start with the cubic slice of side $n$ and double its $D-1$ sides one after the other. This gives $E_1(2n)=2^{D-1}E_1(n)+o(1)$. Since $E_1$ is bounded, $\limsup E_1\le2^{-(D-1)}\limsup E_1$, and so $E_1(n)\to0$.

\paragraph{Step 4: exponential decay.} By Step 3 we may take $\eta$ in \eqref{linear} as small as we like. So $\psi_1(n)=o(n)$, and $\psi_\kappa(n)=o(n)$ for every $\kappa$ by \eqref{comp}. Let $A$ have sides in $[n,\kappa n]$ and let $t\ge n$. Use \eqref{count} with $s=\lceil n/2\rceil$. The sides of $(s,A)$ lie in $[s,2\kappa s]$, so
\begin{equation}\label{epsdecay}
 \eps(t;A)\le e^{-m(n-s)+o(n)}\le e^{-mn/3}
\end{equation}
for $n$ large, depending on $\kappa$. Let $(A',n)$ be a slice whose other sides are $n$ or $2n$. Reading the box $(A',n,2n)$ in two directions,
\[
 2n\,E(A',n)\le\psi(A',n,2n)=n\,E(A',2n)+\log(1+\eps(n;A',2n))\le n\,E(A',2n)+e^{-mn/3}.
\]
Applying this to the $D-1$ sides one after the other, $E_1(n)\le2^{-(D-1)}E_1(2n)+2e^{-mn/3}$ for large $n$. Iterating, and using that $E_1$ is bounded, $E_1(n)\le4e^{-mn/3}$. Now \eqref{comp} gives the bound for $E$, and \eqref{psi} with \eqref{epsdecay} gives $\psi_\kappa(n)\le\kappa n\cdot4\kappa^{D-1}e^{-mn/3}+e^{-mn/3}$. In the two ratios the terms with $f$ cancel. \qed

\section{Examples}\label{examples}

\begin{example}[Zero weights \cite{syl,he}]\label{rigid}
Each site carries a type $j\in\{1,2\}$ and a colour in $\{1,2\}$. A bond in direction $i$ has weight $1$ if the two types agree and, in case the type is not $i$, the colours agree too. Otherwise it has weight $0$. Then $Z(t,L)=2^t+2^L$. So $\lambda_0(L)=2$, the other nonzero eigenvalue is $1$ with multiplicity $2^L$, the gap is $\log2$ on every ring, and $f=0$ and $E(L)=\log2$ for all $L$. Here $w$ and $k$ have zeros and are singular.
\end{example}

\begin{example}[Product of chains]\label{chains}
Let $u$ be the symmetric $(Q+1)\times(Q+1)$ matrix with eigenvalue $1$ on constants and $x\in(0,1)$ on their complement. Its entries are positive. Give each site a pair $(a,a')$, with horizontal weight $u(a,b)$ and vertical weight $u(a',b')$. The model is a product of independent chains, and
\[
 Z(t,L)=(1+Qx^L)^t(1+Qx^t)^L .
\]
The gap is $\log(1/x)$ on every ring and $E(L)=\log(1+Qx^L)$. The excess first falls below half the gap at a length close to $\log Q/\log(1/x)$, which is not bounded in terms of the gap. Near half that length $G$ is close to $\frac12\log Q$, so the bound on $\log a$ cannot be dropped in Theorem~\ref{cross}. These bond matrices are only positive semidefinite.
\end{example}

\begin{example}[Independent copies]\label{copies}
Let $w=k$ satisfy (H1), with gap at least $m$ on every ring. The Ising model at high temperature is an example. Put $M$ independent copies at each site. The weight $w^{\otimes M}$ satisfies (H1), the gap on each ring is unchanged, and the partition function is $Z(t,L)^M$. In every box $Z(2t,L)<Z(t,L)^2$, because $T_L$ has more than one positive eigenvalue. So on any finite set of boxes this ratio tends to $0$ as $M\to\infty$.
\end{example}

\begin{example}[Unbounded excess with zero weights]\label{three}
Let $D=3$ and let $Q\ge2$ be an integer. Each site carries a direction $j\in\{1,2,3\}$ and a colour in $\{1,\dots,Q\}$. A bond in direction $i$ has weight $1$ if neither of its two sites has direction $i$, or if both have direction $i$ and the same colour. Otherwise it has weight $0$. These bond matrices are positive semidefinite. On boxes with sides $t,L,b$,
\begin{equation}\label{lines}
 Z(t,L,b)=(Q^t+Q^L)^b+(Q^t+Q^b)^L+(Q^L+Q^b)^t-Q^{tL}-Q^{tb}-Q^{Lb}.
\end{equation}

\emph{Proof of \eqref{lines}.} If a site has direction $i$, the whole line through it in direction $i$ carries the same direction and colour. So a configuration of weight $1$ is a partition of the box into coloured coordinate lines. All three directions cannot occur. Suppose that the lines $(\cdot,y,z)$, $(x,\cdot,z')$ and $(x'',y'',\cdot)$ do. The line through $(x'',y,z')$ contains $(x,y,z')$, $(x'',y'',z')$ or $(x'',y,z)$, according to its direction, and each of these sites is on one of the three lines, which has another direction. This is a contradiction. If direction $i$ does not occur, each plane perpendicular to $i$ is filled by parallel lines in one of the other two directions. This gives $(Q^{x_j}+Q^{x_k})^{x_i}$ configurations, with $\{i,j,k\}=\{1,2,3\}$. The configurations with a single direction are counted twice, which explains the subtracted terms.

As a function of $t$, \eqref{lines} is $\sum_i\lambda_i^t$ with positive $\lambda_i$, and these sums for all integers $t\ge1$ determine the nonzero eigenvalues. The term $(Q^L+Q^b)^t$ gives the top eigenvalue. The binomial expansions of the first two terms give powers $Q^k$ with integer multiplicities. The subtracted terms remove one copy of $Q^L$, one of $Q^b$ and $Q^{Lb}$ copies of $1$, all of which are present. The second eigenvalue is $Q^{\max(L,b)-1}$, so the gap is at least $\log Q$ on every slice. For fixed $b$ the excess in the strip is $G_b(L)=\log(1+Q^{b-L})\to0$. But $f=0$ and $E(n,n)=n\log Q+\log2$.

The function $Z$ is symmetric, although the weights depend on the direction. So (A) does not follow from (B), the symmetry of $Z$, positive semidefinite bond matrices and $G_B\to0$ in each strip. A proof of (A) needs more than this. The array \eqref{lines} was found by GPT-6.3 Astra, the lattice model by Claude.
\end{example}

\section{Related work and limits}

\paragraph{Quantum chains.} Goel \cite{goel} proves that for translation-invariant finite-range quantum chains a finite certificate exists exactly when the infinite chain has a unique gapped ground state, equivalently a simple ground level and a uniform gap on large rings. This is the closest parallel to Corollary~\ref{cor}, it is earlier, and its argument for the overlap between a ring and two shorter rings is similar in spirit to part (a). Teufel \cite{teufel} obtains convergence of the gaps of rings and an area law by another method. Both concern Hamiltonians. The generator of a classical transfer matrix is in general not local, and we do not see how to deduce Theorem~\ref{main} from them.

\paragraph{Criteria.} Besides \cite{openai,grover,rst}, criteria for a gap on arbitrary rectangular boxes and applications to lattice gauge theory are in \cite{fra}. We found no converse there. An older criterion of another type is known to be sharp: for the nearest-neighbour Ising model, Simon \cite[Theorem~4.4]{simon} obtains from the transfer-matrix gap of one cubic slice a lower bound for the critical inverse temperature, and shows that these bounds converge to the critical value.

\paragraph{Low temperature.} For models with a convergent contour expansion, Borgs and Kotecký \cite[Theorem~4.1]{bk} prove more on periodic cubes: $Z$ is, up to an exponentially small relative error, the sum of one term $e^{-f_qV}$ for each phase $q$. For long cylinders see \cite{bi}. There the input is the expansion. Here it is the gap.

\paragraph{Models with zero weights.} The records of \cite{syl} and \cite{he} are dated 12 and 13 December 2026. The Zenodo record of \cite{he} has been withdrawn, and we have read only its abstract. Growth of the number of ground states with the boundary in classical models is discussed in \cite{von}.

\paragraph{What we have not found.} We searched for Theorems~\ref{main}, \ref{cross} and~\ref{high} in the usual indexes and preprint servers on 23 and 24 December 2026 and did not find them. This does not show that they are new, and we would be grateful for references. The tools are standard: the sum rule is a version for transfer matrices of the double commutator argument for Hamiltonians, and Step 4 of Section~5 is close to the classical fact that a bounded nonconstant random variable is not infinitely divisible \cite[Proposition~I.2.3]{sh}.

\paragraph{Limits.} The theorems assume a gap and do not prove one. They need finitely many states and weights on bonds, and they say nothing about lattice gauge theories or continuum limits. The proof of part (b) uses that $k$ is invertible. The assumption (A) in Theorem~\ref{high} is not derived from (B) and (H1), and we have neither a proof nor a counterexample; see Example~\ref{three}.

\paragraph{Checks.} The program \texttt{anc/check.py} compares the finite statements behind the proof of Theorem~\ref{main} with exact diagonalization on small rings: the identity \eqref{purity}, the inequality with the gap, Lemma~\ref{remove}, the variational inequality, the orthogonality in Lemma~\ref{sum}, and the traces of Examples~\ref{rigid} and~\ref{chains}. The program \texttt{anc/check\_cubes.py} tests the monotonicity statements at the start of Section~6 in $D=3$, the formula \eqref{lines} by counting configurations, and the spectrum in Example~\ref{three} in exact arithmetic. Altered versions of the inequalities fail, as they should. The limits, and Theorems~\ref{cross} and~\ref{high} themselves, are not tested. The programs are also in the repository \url{https://github.com/Jehu-Lara/yang-mills}, folder \texttt{G24}, which may contain earlier versions.

\end{document}